\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,graphicx,hyperref}
\hypersetup{hidelinks,pdftitle={The polynomial cost of critical Gaussian hopping in a flat Chern band},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\T}{\mathbb T}\newcommand{\PP}{\mathbb P}
\newcommand{\ii}{\mathrm i}\newcommand{\dd}{\,\mathrm d}\newcommand{\FS}{\mathrm{FS}}\newcommand{\tr}{\operatorname{tr}}
\title{The polynomial cost of critical Gaussian hopping\\in a flat Chern band}
\author{Mark Gladden - Astra 6.2\\\small EQP.ai research laboratory}\date{}
\begin{document}\maketitle
\begin{abstract}
How rapidly can the hopping matrices of a two-dimensional Hamiltonian decay if an isolated band is exactly flat and has Chern number one? In a fixed periodic orthonormal orbital basis we obtain a sharp answer at the critical Gaussian rate for two orbitals: a quadratic prefactor suffices, and no smaller power suffices. More generally, let $s$ be the codimension of the flat subspace and $C$ its nonzero total Chern number. An anisotropic Gaussian bound with coefficients $a,b$ in the two lattice directions must satisfy $\sqrt{ab}\leq\pi s/(2|C|)$. At equality, a polynomial prefactor of degree $N$ must satisfy $N\geq 2/s$ unless the determinant line of the complement is ideal. The proof relates the excess growth of an entire compound matrix to areas of projective curves on complex lines. Nonideal geometry costs at least $8\pi$ in excess mass, whereas a degree-$N$ prefactor allows at most $4\pi sN$. For two orbitals and $|C|=1$, a known Gaussian--Hermite model of Herzog-Arbeitman and collaborators attains the isotropic endpoint. The converse proved here shows that its quadratic power is necessary; squeezing the windows gives attainment at every aspect ratio.
\end{abstract}

\section{The endpoint question}
For lattice displacement $k=(m,n)$, consider the two envelopes
\[
 e^{-\pi |k|^2/2}\qquad\text{and}\qquad
 (1+|k|)^2e^{-\pi |k|^2/2}.
\]
They have the same quadratic logarithmic decay rate, and every slightly weaker Gaussian bounds either one. For two periodic orbitals and a gapped, exactly flat Chern-one band, no Hamiltonian obeys the first bound up to a constant. Herzog-Arbeitman, Liu, Hu and Fang give an explicit model obeying the second, with the quadratic factor already present in its hopping matrices \cite[Eqs.~(C.17), (D.13)--(D.14)]{half}. Our result is why no smaller power is possible, not the discovery of that example. The distinction is about one Hamiltonian at the specified coefficient. It is invisible to its supremum of admissible strictly weaker Gaussian coefficients.

We use the unit-period Brillouin torus $\T^2=\R^2/\Z^2$. Fix an orthonormal periodic orbital basis throughout. The lattice displacement labels unit cells in this basis; orbital offsets are not absorbed into momentum-dependent phases. The Fourier claim is not invariant under arbitrary momentum-dependent changes of basis. The Hamiltonian
\begin{equation}\label{e:fourier}
 H(x)=\sum_{k\in\Z^2}T_k e^{2\pi\ii k\cdot x},\qquad T_{-k}=T_k^*
\end{equation}
has $q<\infty$ orbitals. Shift a constant flat energy to zero. On the real torus assume the kernel has dimension $1\le r<q$ and is separated by a uniform gap from every nonzero eigenvalue. The complementary energies may disperse or have either sign. Let $s=q-r$ and let $C\ne0$ be the total first Chern number of the kernel, with Berry convention $-\ii e^*\mathrm de$ for a local unit line frame $e$. Matrix norms are operator norms unless otherwise indicated.

We call the following an attained polynomial-Gaussian envelope, with $a,b>0$, $A<\infty$, $N\ge0$:
\begin{equation}\label{e:envelope}
 \|T_{mn}\|\le A(1+|(m,n)|)^N\exp(-am^2-bn^2)
 \quad ((m,n)\in\Z^2).
\end{equation}
The exponent $N$ is a single real number for all coefficients of one model. A necessary exponent in this upper bound is not a lower bound on each coefficient. In particular, excluding all powers below two does not by itself exclude a factor such as $(1+|k|)^2/\log(2+|k|)$. It is not the power seen in a fit over finitely many distances. The corresponding series is entire on the complex surface $X=\C^2/\Z^2$.

\begin{theorem}\label{t:main}
Under these assumptions:
\begin{enumerate}
\item An envelope \eqref{e:envelope} requires $\sqrt{ab}\le\pi s/(2|C|)$.
\item At equality, if the determinant line of the complement is not ideal in the anisotropy of $(a,b)$, then $N\ge 2/s$. Ideality means that the projective column map defined in Section~\ref{s:current} has zero derivative in the null direction \eqref{e:dirs}; it is not a constant-curvature requirement.
\item For $|C|=1$ the exception is impossible. For $q=2$, $r=1$, $|C|=1$, and $\sqrt{ab}=\pi/2$, the smallest attainable degree is exactly two, at every positive aspect ratio.
\end{enumerate}
\end{theorem}

The finite-range no-go theorem of Chen, Mazaheri, Seidel and Tang \cite{chen} makes exact flatness with finite hopping support impossible. Gaussian flat-band models are well established, for instance in work of Kapit and Mueller \cite{km}. Jian, Gu and Qi \cite{jgq} obtain a topological bound on a mean hopping range and characterize the role of elliptic functions in its equality case. Their mean-square range for spectrally flattened models does not decide which power can multiply a fixed Gaussian in a bound on every Fourier coefficient. Conversely, results controlling the decay of the Green function for a finite-range Hamiltonian \cite{bk} concern a different Fourier series. We need a signal of the subleading tail that survives without normalizing an eigenvector or spectrally flattening the dispersive complement.

Bonami, Demange and Jaming \cite[Theorem 6.1]{bdj} characterize polynomial--Gaussian windows from bounds on a continuous ambiguity function. A bound on lattice Fourier coefficients of a Hamiltonian gives neither such windows nor bounds between lattice sites. Likewise, the quantized metric integrals in generalized Landau levels \cite{liu} live on the physical Brillouin torus. The measure used here is different: it lives in imaginary momentum.

For divisors representing a coordinate-pair generator of $H^2((\C^*)^n;\Z)$, Griffiths \cite[Proposition~4.20]{griffiths} obtains a quadratic logarithmic lower bound for the divisor counting function. That leading growth constraint does not determine a hopping prefactor. The mean-current theorem of Favorov, Rashkovskii and Ronkin \cite[Theorem~3.1]{frr} already gives a constant antisymmetric part for the mean of a positive closed almost-periodic current. Here the two constants are the opposite Chern fluxes in \eqref{e:period}. We use them to define a positive measure on imaginary momentum. Subtract from a logarithm of matrix growth the quadratic term forced by topology. At the critical coefficient the remaining budget is logarithmic in radius. Independently, any failure of ideality produces a whole sphere's worth of Fubini--Study area on almost every complex line in each of two families. The coefficient of logarithmic growth measures exactly the kind of global cost that these slices see.

\section{Real topology and a complex rank-one matrix}\label{s:current}
We take $M=\bigwedge^s H$, with its usual exterior-power Hilbert space. Every $(s+1)$-minor of $H$ vanishes identically: it vanishes on the real torus, and applying holomorphic uniqueness in each coordinate extends that equality to $X$. Consequently $M$ has rank at most one everywhere and rank one on $\T^2$. Each entry of $M$ is a degree-$s$ polynomial in $H$. The column line there is the determinant of the orthogonal complement of the kernel so its Berry charge is $c=-C$. For a single flat band one may instead use $M=\operatorname{adj}H$ of the same degree. Its column line is the kernel and $c=C$. Either choice is Hermitian on $\T^2$ and $M(\bar z)^*=M(z)$. We use the former convention in the general theorem and may use the latter in the examples.

\begin{lemma}\label{l:factor}
There are meromorphic column and row maps $\phi,\psi:X\dashrightarrow\PP^{d-1}$, for $d$ the size of $M$. Their indeterminacy sets are discrete. With the normalization $\omega_{\FS}=\ii\partial\bar\partial\log\|u\|^2$ in a holomorphic local lift, their extended curvature currents $\alpha,\beta$ satisfy
\begin{equation}\label{e:current}
 \ii\partial\bar\partial\log\|M\|_F^2=\alpha+\beta+2\pi[D],
\end{equation}
where $D$ is an effective divisor. Away from indeterminacy $\alpha=\phi^*\omega_{\FS}$ and $\beta=\psi^*\omega_{\FS}$.
\end{lemma}
\begin{proof}
In the factorial ring of convergent holomorphic germs at a point, divide the entries of a column that is not the zero germ by their greatest common divisor. The resulting primitive vector $u$ spans the column over the fraction field. Each other column is $h u$ and at each irreducible germ some component of $u$ has valuation zero. Hence $h$ has nonnegative valuation at every irreducible and belongs to the local ring. Taking the greatest common divisor $f$ of all the multipliers gives $M=fuv^{\mathsf T}$ with both vectors primitive. On overlaps any two primitive lifts of the same projective line differ by a unit, by the same valuation argument in both directions. The common zero set of a primitive vector has complex codimension at least two. It is locally finite on the surface. The logarithm of a squared holomorphic vector norm is plurisubharmonic, locally integrable, and changes by a pluriharmonic function under multiplication by a unit. This constructs the positive closed currents across the isolated zeros. Taking the Frobenius norm in the factorization and using Poincar\'e--Lelong on $f$ yields \eqref{e:current}. Complex rank drops and common scalar zeros have not been excluded.
\end{proof}

An earlier example on the same complex torus realizes line bundles of opposite Chern class by theta sections whose product becomes periodic after multiplication by a Gaussian factor \cite[Example~7.4]{bdlt}. This is an analytic factorization, not a bound on the hopping of a gapped Hamiltonian.

Define the real-period average $G(y)=\int_{\T^2}\log\|M(x+\ii y)\|_F^2\dd x$, with unit Haar measure. Each slice has finite integral: its real analytic squared norm is not identically zero by holomorphic uniqueness and its logarithmic zero singularities are integrable. Averaging over the compact real period group preserves plurisubharmonicity and gives a function depending only on $y$. Such a function is convex (restrict to complex lines parallel to real vectors), hence finite and continuous here.

Fix $y$ outside the projected indeterminacies. On the corresponding translated real torus, write
\[
 \alpha=\ii\sum_{j,k} A_{j\bar k}\dd z_j\wedge\mathrm d\bar z_k,
 \qquad \beta=\ii\sum_{j,k} B_{j\bar k}\dd z_j\wedge\mathrm d\bar z_k.
\]
The matrices are positive semidefinite. The exceptional projections in $\R^2$ are locally finite because a bounded closed imaginary box times the real torus is compact. Their complement is path connected. Continuing the maps from the real torus along such paths, the column integral remains $2\pi c$ and the row integral $-2\pi c$. On the physical slice the opposite sign also follows from conjugation of the two lines. Pullback to each translated real torus therefore gives
\begin{equation}\label{e:period}
 \operatorname{Im}\!\int_{\T^2} A_{1\bar2}\dd x=-\pi c,\qquad
 \operatorname{Im}\!\int_{\T^2} B_{1\bar2}\dd x=\pi c .
\end{equation}
Here the charge means $(2\pi)^{-1}\int \mathrm d(-\ii e^*\mathrm de)$: on the real torus the curvature of a normalized local holomorphic lift is $\ii\partial\bar\partial\log\|u\|^2$ pulled back from $X$. This fixes the sign even if the opposite Berry convention is used elsewhere. The sign in \eqref{e:period} follows from $\ii(A_{1\bar2}-A_{2\bar1})=-2\operatorname{Im} A_{1\bar2}$.

Set $y=(\sqrt a\,\eta_1,\sqrt b\,\eta_2)$ and write $J\eta=y$. With $\sigma=\operatorname{sgn}(c)$ introduce the directions
\begin{equation}\label{e:dirs}
 v_+=(\sqrt a,\ii\sigma\sqrt b),\qquad v_-=(\sqrt a,-\ii\sigma\sqrt b).
\end{equation}
Write $S_+=\sum (v_+)_j A_{j\bar k}\overline{(v_+)_k}$ and define $S_-$ with $B,v_-$. Both are nonnegative squared projective derivatives. By \eqref{e:period}, the average of $S_+$ is the averaged weighted trace $aA_{1\bar1}+bA_{2\bar2}$ minus $2\pi |c|\sqrt{ab}$. The same is true for the row. Let
\begin{equation}\label{e:U}
 U(\eta)=G(J\eta)-4\pi |c|\sqrt{ab}\,|\eta|^2,\qquad
 \mu=\Delta_\eta U .
\end{equation}
When integrated over $x$, the two diagonal complex second derivatives of a potential reduce to one quarter of its real imaginary-coordinate second derivatives. Consequently \eqref{e:current} gives the measure inequality
\begin{equation}\label{e:measure}
 \mu\ \ge\ 4\left(\int_{\T^2}(S_++S_-)(x+\ii J\eta)\dd x\right)\dd^2\eta.
\end{equation}
Indeed, away from the discrete exceptional projections the smooth column and row traces give the stated density upon subtraction of $16\pi |c|\sqrt{ab}$. The divisor contributes a nonnegative measure. At the exceptional projections the original trace current has only a nonnegative singular contribution, and the subtracted Lebesgue density has no atoms. This proves \eqref{e:measure} globally, interpreting the displayed density almost everywhere. In particular $U$ is subharmonic.

\section{One sphere of area on each nonconstant slice}
We call the column ideal if $\mathrm d\phi(v_+)=0$ on its regular locus. Equivalently $S_+$ vanishes on the entire physical torus: in local projective coordinates all directional derivatives are holomorphic and total-real uniqueness extends their vanishing. Conjugate reflection identifies $\psi(z)=\overline{\phi(\bar z)}$ wherever the two sides are defined.
\begin{prop}\label{p:area}
If the column is nonideal then $\mu(\R^2)\ge 8\pi$. The mass may be infinite.
\end{prop}
\begin{proof}
For $x\in\T^2$ consider $f_x(w)=\phi(x+v_+w)$ and $h_x(w)=\psi(x+v_-w)$ for $w\in\C$. For $w=t+\ii u$, the imaginary coordinates of the first plane are $(\sqrt a\,u,\sigma\sqrt b\,t)$ and its real coordinates are $(x_1+\sqrt a\,t,x_2-\sigma\sqrt b\,u)$. A fixed indeterminacy point thus determines one $w$ and one $x$ modulo the lattice. Excluding countably many $x$ removes every such point for both families. Scalar zeros of $M$ outside indeterminacy do not matter for its projective maps.

A regular slice has area form $f_x^*\omega_{\FS}=2S_+(x+v_+ w)\dd t\dd u$. Translation of real $x$ preserves Haar measure and $(t,u)\mapsto\eta=(u,\sigma t)$ has unit absolute Jacobian. Tonelli applied first on a disk and then on the plane gives
\begin{align}\label{e:slice}
 \mu(\R^2)\ \ge\
 2\int_{\T^2}\!\left[\int_\C f_x^*\omega_{\FS}\right]\dd x+
 2\int_{\T^2}\!\left[\int_\C h_x^*\omega_{\FS}\right]\dd x .
\end{align}
For the row the corresponding transformation is $(u,-\sigma t)$. The disk version holds with the same disk radius in the $\eta$ and $w$ planes.

The function $x\mapsto S_+(x)$ is nonnegative and real analytic on the physical torus. In the nonideal case it is not identically zero, hence is positive for almost every $x$. Those $f_x$ are nonconstant even near the origin. Also $h_x(w)=\overline{f_x(\bar w)}$, so the row planes have the same areas. If an entire holomorphic plane in projective space has finite area, the finite-energy removable-singularity theorem applied at infinity extends it holomorphically to a sphere \cite{wendl}. Its area with our normalization is then $2\pi$ times its hyperplane degree, at least $2\pi$ if nonconstant. Infinite area satisfies the same lower bound. Substituting two unit-measure families in \eqref{e:slice} gives $8\pi$.
\end{proof}

\begin{lemma}\label{l:degree}
If $|c|=1$ the column is nonideal.
\end{lemma}
\begin{proof}
Under the ideal hypothesis the column on the real torus descends to a holomorphic map on the elliptic curve of transverse coordinates
\[
 \zeta=z_2-\ii\sigma\sqrt{b/a}\,z_1\pmod{\Z+\ii\sqrt{b/a}\,\Z}.
\]
Indeed around each physical point it is a regular map with zero derivative in the complex leaf direction and hence holomorphic in $\zeta$ alone. The real torus maps bijectively onto this elliptic curve and periodicity glues these local descriptions. No conclusion about a singular complex slice was needed. Up to orientation the pullback of the hyperplane class has degree $|c|$, and the map is nonconstant. If the degree were one, Riemann--Roch on an elliptic curve would give exactly one independent holomorphic section of the pullback line bundle. It has a zero. Multiples of it cannot generate the bundle everywhere, whereas the pullbacks of projective coordinate sections do. This is the degree-one obstruction familiar in periodic ideal-band geometry \cite{jgq}.
\end{proof}

\begin{figure}[htbp]\centering
\includegraphics[width=.87\linewidth]{figures/budget.pdf}
\caption{At the critical Gaussian coefficient, a nonideal determinant line requires $2\le\mu(\R^2)/(4\pi)\le sN$. The shaded region satisfies these necessary inequalities; it is not an existence diagram. The dot is attained with two orbitals, $|C|=1$, and $N=2$.}\label{f:budget}
\end{figure}

\section{Translating the mass into a hopping power}
The circle mean of a function $V$ about zero is denoted by $\overline V(R)$. The disk formula for the continuous subharmonic function $U$ reads
\begin{equation}\label{e:jensen}
 \overline U(R)-U(0)=\frac1{2\pi}\int_{|\eta|<R}\log\frac R{|\eta|}\dd\mu(\eta).
\end{equation}
It follows by integrating the flux formula on concentric circles, or first applying it to smooth convolutions. The right side is nonnegative. For any fixed $R_0>0$ and $R>R_0$, the contribution of the inner disk is at least $\mu(B_{R_0})\log(R/R_0)/(2\pi)$. Sending first $R$ then $R_0$ to infinity gives
\begin{equation}\label{e:log}
 \liminf_{R\to\infty}\frac{\overline U(R)-U(0)}{\log R}\ge\frac{\mu(\R^2)}{2\pi}.
\end{equation}
In the nonideal case this coefficient is at least four.

On the other hand, completing squares in \eqref{e:fourier} gives
\[
 \|H(x+\ii y)\|\le K(1+|y|)^N
 \exp\bigl(\pi^2 y_1^2/a+\pi^2 y_2^2/b\bigr).
\]
For example the shifted first Gaussian is $\exp[-a(m+\pi y_1/a)^2]$; the centered polynomial-Gaussian lattice sum is uniformly bounded as its center traverses a unit cell. The triangle inequality bounds the original power by a constant times $(1+|y|)^N$ times a centered power. Because $M$ is degree $s$, this proves
\begin{equation}\label{e:upper}
 U(\eta)\le K'+2sN\log(2+|\eta|)+
 \bigl(2s\pi^2-4\pi|c|\sqrt{ab}\bigr)|\eta|^2 .
\end{equation}
A negative quadratic coefficient contradicts \eqref{e:jensen}. At equality \eqref{e:log} implies $\mu(\R^2)\le4\pi sN$. Proposition~\ref{p:area} and Lemma~\ref{l:degree} give the necessity statements of Theorem~\ref{t:main}. This argument also distinguishes finite polynomial cost from a bounded prefactor: $N=0$ gives $\mu=0$, so both directional projective derivatives vanish, and the effective scalar divisor vanishes: its positive current has zero trace with strictly positive weights. There is no reason for the curvature on the physical torus to be constant. Figure~\ref{f:budget} shows where the two inequalities meet.

The exponent test has a short proof. Suppose
$\|T_{mn}\|\le A\exp(-a|m|^p-b|n|^h)$ with $p,h>1$. Then $1/p+1/h\ge1$. The series is again entire, and the proof of subharmonicity used only that fact and the real gap, not the Gaussian estimate. Choosing the positive scales independently in \eqref{e:U} shows that the mean of $G$ on $(R_1\cos\theta,R_2\sin\theta)$ is at least $G(0)+4\pi|c|R_1R_2$. Splitting off half the decay for summability and optimizing the rest gives $G(y)\le K(1+|y_1|^{p'}+|y_2|^{h'})$ with $p'=p/(p-1)$ and $h'=h/(h-1)$. Put $R_1=t^{1/p'}$, $R_2=t^{1/h'}$. The inequality $1/p'+1/h'\le1$ follows. This exponent test alone would not distinguish the two envelopes at the beginning of the paper.

\section{Attainment with two windows}\label{s:attain}
Let $x,y$ in this section be the two \emph{real} momentum coordinates, not real and imaginary parts. For $\alpha>0$ take the Gaussian and its first Hermite window
\begin{align*}
 f_0(t)&=e^{-\alpha t^2}, & f_1(t)&=2\sqrt\alpha\,t e^{-\alpha t^2},\\
 u_j(x,y)&=\sum_{\ell\in\Z} f_j(x-\ell)e^{2\pi\ii\ell y},
 & H&=(u^*u)I_2-uu^* .
\end{align*}
The components $u_j$ are Zak transforms of the two windows. These windows and their ambiguity functions are classical \cite{bdj,gl}. The scalar multiwindow frame theorem of Gr\"ochenig, Romero and St\"ockler \cite[Corollaries~6.3--6.4]{grs} also gives a positive lower bound for this pair on the unit lattice, including the squeezed Gaussian and its derivative. We give the direct theta-function check below. The matrix $H$ is periodic since $u(x+1,y)=e^{2\pi\ii y}u(x,y)$ and $u(x,y+1)=u(x,y)$. It has one eigenvalue zero and one $g(x,y)=\|u(x,y)\|^2$. To see $g>0$, write
\[
 u_0=e^{-\alpha x^2}\,\vartheta_3(\pi y-\ii\alpha x,e^{-\alpha}).
\]
The Jacobi product, or the degree-one theta divisor, has one simple zero per period cell. In the product the factors $1+e^{-(2j-1)\alpha} e^{\pm2\ii (\pi y-\ii\alpha x)}$, $j\ge1$, give that zero modulo periods at $x=y=1/2$. As $u_1=-\partial_xu_0/\sqrt\alpha$, the components have no common real zero. Compactness gives a positive gap. The right and left edge connections of the normalized $u$ differ by $2\pi\dd y$ and the horizontal edges cancel, giving kernel Chern number $+1$. Complex conjugation of the physical model reverses its sign without changing the envelope.

Set $a=\pi^2/(2\alpha)$, $b=\alpha/2$, $\xi=\sqrt\alpha n+\ii\pi m/\sqrt\alpha$ and $t=|\xi|^2$. With the signs in \eqref{e:fourier}, the hopping coefficients are
\begin{equation}\label{e:hermite}
 T_{mn}=\sqrt{\frac{\pi}{2\alpha}}(-1)^{mn}e^{-t/2}
 \begin{pmatrix}1-t&-\bar\xi\\ \xi&1\end{pmatrix}.
\end{equation}
At $\alpha=\pi$, \eqref{e:hermite} reproduces the earlier coefficients $h_{(m,n)}$ of \cite[Eqs.~(C.17), (D.14)]{half}: $T_{mn}=2^{-1/2}(-1)^{m+n}D h_{(m,n)}D$, with $D=\operatorname{diag}(2\sqrt\pi,1)$. The sign translates momentum by half a zone in both directions; the Fourier conventions also reverse both axes. This is a fixed invertible congruence, not a unitary basis change. For general aspect ratio, we squeeze the windows rather than rescale the torus.

For verification take the Fourier coefficients of $uu^*$. Integration in $y$ fixes the two window centers to differ by $n$. The sum over the common center unfolds the $x$ integral into the Fourier transform of $f_i(t_0)f_j(t_0+n)$ on $\R$. On centering at $v=t_0+n/2$, that integral contributes $(-1)^{mn}\sqrt{\pi/(2\alpha)}\exp[-\alpha n^2/2-\pi^2m^2/(2\alpha)]$. The normalized first and second Gaussian Fourier moments are $-\ii\pi m/(2\alpha)$ and $1/(4\alpha)-\pi^2m^2/(4\alpha^2)$. Substitution of the two linear windows, followed by the map $B\mapsto\tr(B)I-B$, yields \eqref{e:hermite}. The displayed core matrix has determinant one and Frobenius norm squared $2+t^2$. Its largest singular value is $(\sqrt{4+t^2}+t)/2$. This proves attainment with $N=2$ for every critical aspect ratio, completing Theorem~\ref{t:main}. For these models the lower and upper mass bounds coincide, so $\mu(\R^2)=8\pi$. Figure~\ref{f:hopping} separates the Gaussian decay from its endpoint cost.
\begin{figure}[htbp]\centering
\includegraphics[width=.97\linewidth]{figures/hopping.pdf}
\caption{Exact Gaussian--Hermite coefficients along $n=0$ for $\alpha=\pi$. At left the Gaussian alone is normalized to agree at $m=0$; the ordinate is logarithmic. At right the Gaussian is divided out: the remaining norm is $(\sqrt{4+t^2}+t)/2\sim\pi m^2$ with $t=\pi m^2$. The dashed line at one is a constant-prefactor reference. Markers represent integer displacements, not a fitted decay rate.}\label{f:hopping}
\end{figure}

\paragraph{A reproducible gap bound.}
In the isotropic case $\alpha=\pi$ the constant Fourier coefficient of $\tr H$ is $\sqrt2$. Thus its minimum is bounded below by
\begin{equation}\label{e:gap}
 \sqrt2-\frac1{\sqrt2}
 \sum_{(m,n)\ne(0,0)}\bigl(\pi(m^2+n^2)-2\bigr)e^{-\pi(m^2+n^2)/2}>0.13 .
\end{equation}
To verify \eqref{e:gap}, take $L=8$ and $S_j=\sum_{|n|\le L}|n|^j e^{-\pi n^2/2}$ for $j=0,2$, with $0^0=1$. The omitted one-dimensional tails are bounded by
\[
 d_j=\frac{2(L+1)^j e^{-\pi (L+1)^2/2}}
 {1-[(L+2)/(L+1)]^j e^{-\pi(2L+3)/2}} .
\]
Outside the square bound the absolute polynomial by $2+\pi(m^2+n^2)$. The omitted sum including $1/\sqrt2$ is then at most
$[2(2S_0d_0+d_0^2)+2\pi(S_2d_0+S_0d_2+d_2d_0)]/\sqrt2$.
The finite square sum including $1/\sqrt2$ lies between $1.28096848$ and $1.28096849$, and this tail is less than $6\cdot10^{-53}$. The analytic nonvanishing argument suffices independently of these interval evaluations.

\paragraph{Approach from inside the boundary.}
For two-orbital Hamiltonians with an isolated zero flat band, $|C|=1$, and gap $\Delta_H$, define the isotropic envelope constant
\[
 B(\epsilon)=\inf_H\frac1{\Delta_H}\sup_{k\in\Z^2}
   e^{(1-\epsilon)\pi |k|^2/2}\|T_k\|,\qquad 0<\epsilon<1 .
\]
The Gaussian is isotropic; no symmetry of $H$ is required. Then $B(\epsilon)\to\infty$ as $\epsilon\downarrow0$, but $B(\epsilon)=O(\epsilon^{-1})$. For the first assertion, a contrary bounded subsequence of near-minimizers can be normalized to have unit gap. Its coefficients are dominated by a common summable Gaussian, so diagonal extraction gives a coefficientwise limit with uniform convergence on the real torus. It still has a zero band and gap at least one. The spectral projections converge uniformly by a fixed contour in the gap and their bundles are isomorphic for all sufficiently large indices. The limiting Hamiltonian would have a bounded critical envelope, contrary to Theorem~\ref{t:main}. The upper bound already follows from the earlier isotropic construction \cite[Eq.~(D.14)]{half}, equivalently from \eqref{e:hermite}, since $(1+t)e^{-\epsilon t/2}=O(\epsilon^{-1})$ uniformly in $t\ge0$. There is no matching inverse-power lower bound in this argument. The pointwise power obstruction for one critical model and an estimate uniform over a varying sequence of models have different quantifiers.

\section{A limitation of the total mass bound}\label{s:limit}
A total cost on the imaginary plane need not be visible at a prescribed radius. We show this with a Chern-two control, using the kernel convention $M=\operatorname{adj} H$. The centered bounded-prefactor seed already occurs, up to normalization, momentum translation and the complementary-line convention, in Behrmann, Liu and Bergholtz \cite[Eq.~(2), $q=M=2$]{blb}. In real variables $x,y$ put
\begin{align*}
 u_j(x,y)&=\sum_{\ell\in\Z}e^{-2\pi(y+\ell+j/2)^2}
          e^{2\pi\ii(2\ell+j)x},\quad j=0,1,\\
 u_\lambda&=u+\lambda\partial_yu,\qquad
 H_\lambda=(u_\lambda^*u_\lambda)I_2-u_\lambda u_\lambda^*,\quad \lambda\in\R .
\end{align*}
The perturbed vector also follows from an earlier construction. Set $(k_x,k_y)=2\pi(x,y)$; take the four theta and covariant-derivative components in \cite[Eqs.~(D.37), (D.42)]{half} with relative weight one. Combine each adjacent pair with coefficients $(1,2\pi\ii\lambda)$ and multiply by $e^{-2\pi y^2}$ to obtain $u_\lambda$. Applying the weighted parent recipe (D.13) to the compressed vector before this scalar multiplication gives $2H_\lambda$; this is not a submatrix of the four-band parent (D.48). What we establish below is how the excess measure escapes in this family, not a new theta construction.

Both components are periodic in $x$ and acquire $e^{-4\pi\ii x}$ when $y$ increases by one. The basic sections have no common real zero. Indeed after their shared factor $e^{-2\pi y^2}$ is removed, they are independent holomorphic sections in $x+\ii y$ of the same degree-two theta bundle. They are independent by their even and odd $x$ harmonics. Riemann--Roch gives two sections and only one after imposing vanishing at any specified point. Thus $H_0$ is gapped and its kernel has charge two. The differentiated sections obey the same transitions, and small real $|\lambda|$ preserves a positive gap by compactness.

At $\lambda=0$ the Gaussian Fourier coefficient of $(uu^*)_{ij}$ vanishes for odd $m-i+j$. For even $m-i+j$ it equals
\[
 \tfrac12 e^{-\pi(m^2+n^2)/4}e^{\ii\pi n(m+2j)/2}.
\]
For the allowed parities, a derivative perturbation multiplies this coefficient by
\begin{equation}\label{e:jet}
 1+2\pi\lambda^2+2\pi\ii\lambda n-\pi^2\lambda^2(m^2+n^2).
\end{equation}
Indeed the $x$ integral fixes the separation between Gaussian centers to be $m/2$. Unfolding the $y$ integral with centered variable $v$ leaves the extra factor $(1-4\pi\lambda v)^2-\pi^2\lambda^2m^2$. Its weighted moments $\langle v\rangle=-\ii n/4$ and $\langle v^2\rangle=1/(8\pi)-n^2/16$ give \eqref{e:jet}. The same multiplier applies to $H$ by linearity. Thus $a=b=\pi/4$ is attained with $N=0$ at $\lambda=0$ and $N=2$ for small $\lambda\ne0$.

For the specific parameters in Figure~\ref{f:disks}, a uniform gap can be shown without a mesh. The trace has nonzero unperturbed coefficients only at $(m,n)=(2k,2\ell)$; their absolute values are $e^{-\pi(k^2+\ell^2)}$. Its constant coefficient after perturbation is $1+2\pi\lambda^2$. Write $L=0.10$ and $Q_j=\sum_{n\in\Z}|n|^j e^{-\pi n^2}$ for $j=0,1,2$ ($0^0=1$). The triangle inequality in \eqref{e:jet} gives, for every $|\lambda|\le L$,
\[
 \min_{x,y}\tr H_\lambda\ge 1-(1+2\pi L^2)(Q_0^2-1)
       -4\pi L Q_0Q_1-8\pi^2L^2Q_0Q_2>0.61 .
\]
For example, summing through $|n|=8$ and bounding the remaining tail by the geometric ratio $(10/9)^j e^{-19\pi}$ gives $Q_0<1.08644$, $Q_1<0.08645$, $Q_2<0.08646$. This covers all three plotted parameters.

Set $d=\sqrt{\pi/4}$ and $\kappa=4\pi d$. On a complex leaf starting from a physical point $(x,y)$, translating to $(x+dw,y+\ii dw)$ multiplies all terms of $u$ by the same nonzero factor $e^{2\pi d^2w^2-4\pi\ii dyw}$. Differentiation in $y$ then gives
\[
 f_{x,y}(w)=\bigl[u(x,y)+\lambda\partial_yu(x,y)-\ii\kappa\lambda w\,u(x,y)\bigr].
\]
For generic physical points $u$ and $\partial_y u$ are independent: otherwise the projective map would be independent of $y$, giving zero curvature integral. Real analyticity gives the claim off a set of measure zero. For $\lambda\ne0$ at such a basepoint the two affine coefficients are independent, so the slice extends from $\C$ to a projective line of degree one. At exceptional basepoints complex rank drops can really occur: by parity $\partial_yu(0,0)=0$, and at $w=-\ii/(\kappa\lambda)$ the continued column vector vanishes, although the physical gap stays open. In particular \eqref{e:slice} accounts for at least $8\pi$, and the critical $N=2$ upper bound accounts for at most $8\pi$. The change of variables giving \eqref{e:slice} works for every nonnegative test function of $\eta$, not just for the total. Consequently the difference between $\mu_\lambda$ and the two averaged slice measures, pushed to the $\eta$-plane, is a positive measure of total mass zero. The measures agree on every disk. On a fixed $w$ disk the curves above tend smoothly to constants for almost every physical basepoint when $\lambda\to0$. The area on the disk is bounded by $2\pi$ on each generic plane. Dominated convergence now gives $\mu_\lambda(B_R)\to0$ for each fixed $R$, even though $\mu_\lambda(\R^2)=8\pi$ for all small nonzero $\lambda$. This is a failure of uniform tightness in charge two, not an obstruction to a bound using additional charge-one information.

Figure~\ref{f:disks} quantifies the effect. For a generic slice $[A+wB]$, write $w_0=-B^*A/\|B\|^2$ and $h=|A_1B_2-A_2B_1|/\|B\|^2$. Its area density is $2h^2/(|w-w_0|^2+h^2)^2$. The fraction of its area in $|w|<R$ is
\[
 \frac12\left(1+\frac{D_R}{\sqrt{D_R^2+4R^2h^2}}\right),
 \qquad D_R=R^2-|w_0|^2-h^2 .
\]
Indeed the density is one half the Laplacian of $\log(|w-w_0|^2+h^2)$. Integrating the radial derivative around the boundary gives the formula. The disk fraction for the excess measure is the torus average of these slice fractions, since the conjugate row family contributes equally.
\begin{figure}[htbp]\centering
\includegraphics[width=.9\linewidth]{figures/disks.pdf}
\caption{Escape of excess mass in the charge-two theta family. Markers are averages of the analytic disk fraction over a shifted $128\times128$ torus grid at nine radii on a base-two logarithmic horizontal axis; segments guide the eye. At $R=1$ the fraction falls from about $0.67$ to $0.00014$ as $\lambda$ decreases from $0.10$ to $0.02$. The total $8\pi$ is exact for the three nonzero parameters; the plotted fractions are quadratures, not error-certified bounds.}\label{f:disks}
\end{figure}

The estimates concern an exactly flat isolated subspace in a fixed periodic basis. An approximately flat eigenvalue need not give an entire rank-one compound, so these results do not supply a quantitative bandwidth floor. Neither sharpness of the power $2/s$ for general orbital number nor quantization of all possible excess masses follows from the two-orbital construction.

\newpage\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}\small\raggedright\setlength{\itemsep}{3pt}
\bibitem{chen} L. Chen, T. Mazaheri, A. Seidel and X. Tang, The impossibility of exactly flat non-trivial Chern bands in strictly local periodic tight binding models, \href{https://arxiv.org/abs/1311.4956}{arXiv:1311.4956} (2013).
\bibitem{km} E. Kapit and E. Mueller, Exact parent Hamiltonian for the quantum Hall states in an optical lattice, \href{https://arxiv.org/abs/1005.3282}{arXiv:1005.3282} (2010).
\bibitem{jgq} C.-M. Jian, Z.-C. Gu and X.-L. Qi, Momentum-space instantons and maximally localized flat-band topological Hamiltonians, \href{https://arxiv.org/abs/1209.3861}{arXiv:1209.3861} (2012).
\bibitem{bk} R. Bezrukavnikov and A. Kapustin, Localization properties of Chern insulators, \href{https://arxiv.org/abs/1808.07602}{arXiv:1808.07602} (2018).
\bibitem{bdj} A. Bonami, B. Demange and P. Jaming, Hermite functions and uncertainty principles for the Fourier and the windowed Fourier transforms, \href{https://arxiv.org/abs/math/0102111}{arXiv:math/0102111} (2001).
\bibitem{liu} Z. Liu, B. Mera, M. Fujimoto, T. Ozawa and J. Wang, Theory of generalized Landau levels and implication for non-Abelian states, \href{https://arxiv.org/abs/2405.14479}{arXiv:2405.14479} (2024).
\bibitem{wendl} C. Wendl, Lectures on holomorphic curves in symplectic and contact geometry, removable singularity theorem, Proposition~5.16, \href{https://arxiv.org/abs/1011.1690}{arXiv:1011.1690} (2010).
\bibitem{gl} K. Gr\"ochenig and Y. Lyubarskii, Gabor (super)frames with Hermite functions, \href{https://arxiv.org/abs/0804.4613}{arXiv:0804.4613} (2008).
\bibitem{half} J. Herzog-Arbeitman, R.-H. Liu, J. Hu and C. Fang, Exact fractional Chern insulators from Hubbard interactions, \href{https://arxiv.org/abs/2611.25010v2}{arXiv:2611.25010v2} (2026).
\bibitem{grs} K. Gr\"ochenig, J.~L. Romero and J. St\"ockler, Sharp results on sampling with derivatives in shift-invariant spaces and multi-window Gabor frames, \emph{Constr. Approx.} \textbf{51}, 1--25 (2020), \href{https://arxiv.org/abs/1712.07899v2}{arXiv:1712.07899v2}.
\bibitem{blb} J. Behrmann, Z. Liu and E.~J. Bergholtz, Model fractional Chern insulators, \emph{Phys. Rev. Lett.} \textbf{116}, 216802 (2016), \href{https://doi.org/10.1103/PhysRevLett.116.216802}{doi:10.1103/PhysRevLett.116.216802}.
\bibitem{griffiths} P.~A. Griffiths, Function theory of finite order on algebraic varieties. I(A), \emph{J. Differential Geom.} \textbf{6}, 285--306 (1972), \href{https://doi.org/10.4310/jdg/1214430494}{doi:10.4310/jdg/1214430494}.
\bibitem{bdlt} E.~M. Babalic, D. Doryn, C.~I. Lazaroiu and M. Tavakol, On B-type open-closed Landau--Ginzburg theories defined on Calabi--Yau Stein manifolds, \href{https://arxiv.org/abs/1610.09813v3}{arXiv:1610.09813v3} (2018).
\bibitem{frr} S. Favorov, A. Rashkovskii and L. Ronkin, Almost periodic currents, chains and divisors in tube domains, \emph{Israel Math. Conf. Proc.} \textbf{15}, 67--88 (2001), \href{https://arxiv.org/abs/math/0701862}{arXiv:math/0701862}.
\end{thebibliography}
\end{document}